\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The PPT-squared conjecture holds for spin-factor maps},
  pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\Herm}{\mathrm{Herm}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\operatorname{op}}
\newcommand{\Sep}{\mathrm{Sep}}
\newcommand{\Pos}{\mathrm{Pos}}
\newcommand{\SOp}{\mathrm{SO}^{+}(1,5)}
\newcommand{\GL}{\mathrm{GL}_4(\C)}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\begin{document}

\title{The PPT$^2$ conjecture holds for spin-factor maps}
\author{Tejasvi Singh Tomar}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}
\subjclass[2020]{81P40; 47L07, 15A69, 46L07}
\keywords{PPT squared conjecture, entanglement breaking map, completely copositive map, spin factor, Lorentz cone, Clifford algebra, Kadison--Schwarz inequality, Schmidt number}

\begin{abstract}
The PPT$^2$ conjecture asserts that the composition of two completely positive and completely copositive maps is entanglement breaking. It fails in dimension ten, and for maps on $\M_4$ it is open. Let $\cS\subset\M_4$ be the real span of the identity $\gamma_0$ and five pairwise anticommuting Hermitian unitaries $\gamma_1,\dots,\gamma_5$. It is a spin factor whose positive cone is a Lorentz cone. We prove the conjecture for all compositions $\Psi\circ\Phi$ of completely positive maps $\Phi\colon\M_4\to\M_k$ and $\Psi\colon\M_k\to\M_4$, with $k$ arbitrary, such that the ranges of $\Psi$ and of the adjoint $\Phi^{*}$ lie in invertible congruences of the complex span of $\cS$. Such maps are automatically completely copositive, and the class contains maps whose Choi matrices are entangled. A theorem of Hildebrand on separability for pairs of Lorentz cones reduces the claim to one trace inequality between the coefficient matrices of the two Choi matrices. We derive this inequality from the operator inequality $\sum_{j=1}^{5}F_jF_0^{-1}F_j\preceq F_0$, valid whenever $\sum_{\mu=0}^{5}F_\mu\otimes\gamma_\mu\succeq 0$ and $F_0\succ 0$, which in turn follows from the Kadison--Schwarz inequality. As a corollary, $\Psi\circ\Phi$ is entanglement breaking whenever $\Psi$ is such a map and $\Phi$ is a completely positive map with Kraus operators of rank at most two.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A linear map $\Phi\colon\M_m\to\M_n$ is completely positive if $\id_r\otimes\Phi$ is positive for all $r$, and completely copositive if $\Phi$ composed with the transpose is completely positive. We call $\Phi$ a PPT map if it is both. It is entanglement breaking if $(\id_r\otimes\Phi)(X)$ is separable for every positive semidefinite $X\in\M_r\otimes\M_m$, equivalently, if its Choi matrix $C_\Phi=\sum_{i,j}E_{ij}\otimes\Phi(E_{ij})$ is separable \cite{HSR03}. Christandl's PPT$^2$ conjecture \cite{Chr12} asserts that $\Psi\circ\Phi$ is entanglement breaking for all PPT maps $\Phi\colon\M_m\to\M_k$ and $\Psi\colon\M_k\to\M_n$.

In general the conjecture is false. OpenAI \cite{OAI26} constructed a pair of PPT maps on $\M_{10}$ whose composition is not entanglement breaking, and a trace-preserving PPT map on $\M_{21}$ whose square is not; Das, B\"auml and Horodecki reproduced both with an independent exact certificate \cite{DBH26}, and a preprint of Correia gives a single map on $\M_{10}$ \cite{Cor26b}. For maps on $\M_d$ with $4\le d\le9$ the conjecture is open. It holds for maps on $\M_3$ \cite{CMHW19,CYT19}, when one of the three algebras is $\M_2$ \cite{Hen26,LQ26}, and when the intermediate algebra and one of the other two are $\M_3$ \cite[Corollary~2(2)]{Hen26b}. The iterates of a unital or trace-preserving PPT map approach the entanglement breaking maps \cite{KMP18}, unital PPT channels become entanglement breaking after finitely many iterations \cite{RJP18}, and so do all PPT maps \cite{Par26}. The conjecture also holds for several families defined by symmetry or by randomness \cite{CYZ18,SN22,NP26,Pru25,ParSp}, among them the maps on $\M_4$ that are covariant under the unitary symplectic group \cite{Pru25,ParSp}.

We prove it for a class of maps defined by an operator system of $\M_4$ rather than by a symmetry. Let $\gamma_1,\dots,\gamma_5\in\M_4$ be Hermitian matrices with
\begin{equation}\label{eq:clifford}
\gamma_i\gamma_j+\gamma_j\gamma_i=2\delta_{ij}I\qquad(1\le i,j\le 5),
\end{equation}
put $\gamma_0=I$, and let $\cS=\mathrm{span}_\R\{\gamma_0,\dots,\gamma_5\}$ and $\cS_\C=\cS+i\cS$. For instance, with the Pauli matrices $X,Y,Z$ one can take $(\gamma_1,\dots,\gamma_5)=(X\otimes I,\,Y\otimes I,\,Z\otimes X,\,Z\otimes Y,\,Z\otimes Z)$. The space $\cS$ is a spin factor whose positive semidefinite elements form a Lorentz cone (Section~\ref{sec:prelim}).

\begin{definition}\label{def:class}
A completely positive map $\Psi\colon\M_k\to\M_4$ is a \emph{spin-factor map} if $\Psi(\M_k)\subseteq T\cS_\C T^{\dagger}$ for some $T\in\GL$. A completely positive map $\Phi\colon\M_4\to\M_k$ is a spin-factor map if its adjoint $\Phi^{*}$ is one.
\end{definition}

\begin{theorem}\label{thm:main}
Let $k\ge 1$, and let $\Phi\colon\M_4\to\M_k$ and $\Psi\colon\M_k\to\M_4$ be spin-factor maps. Then $\Phi$ and $\Psi$ are completely copositive, and $\Psi\circ\Phi$ is entanglement breaking.
\end{theorem}

Here the intermediate dimension $k$ is arbitrary, and for $k\le 4$ the theorem is a special case of the PPT$^2$ conjecture on $\M_4$; the two maps may use different matrices $T$. Since the class contains PPT maps that are not entanglement breaking (Example~\ref{ex:entangled}), Theorem~\ref{thm:main} is not a consequence of the trivial case in which one factor is entanglement breaking. The map in Example~\ref{ex:entangled} is, in addition, covariant under the unitary symplectic group, and its square is entanglement breaking by \cite{Pru25,ParSp}; what Theorem~\ref{thm:main} adds for this map are its compositions with arbitrary spin-factor maps.

The proof has three steps. First, in the basis $\gamma_\mu$ the Choi matrix of the composition becomes, after a local congruence, $\sum_{\mu,\nu}X_{\mu\nu}\gamma_\mu\otimes\gamma_\nu$ for a real $6\times 6$ matrix $X$. A theorem of Hildebrand \cite{Hil07} decides when $X$ is a sum of products of vectors in the Lorentz cone. It turns separability into two semidefinite conditions (Proposition~\ref{prop:hildebrand}), one of which holds automatically. Second, by the symmetry of the Lorentz cone, the other condition reduces to the trace inequality
\begin{equation}\label{eq:cpi}
\sum_{i=1}^{5}\Tr(F_iG_i)\le\Tr(F_0G_0)
\end{equation}
for all tuples $(F_\mu)$ and $(G_\mu)$ of Hermitian $k\times k$ matrices with $\sum_\mu F_\mu\otimes\gamma_\mu\succeq 0$ and $\sum_\mu G_\mu\otimes\gamma_\mu\succeq 0$ (Proposition~\ref{prop:reduction}). Third, we prove \eqref{eq:cpi} (Proposition~\ref{prop:cpi}). The proof rests on the operator inequality
\begin{equation}\label{eq:lemmaL}
\sum_{j=1}^{5}F_jF_0^{-1}F_j\preceq F_0\qquad(F_0\succ 0),
\end{equation}
which we derive from the Kadison--Schwarz inequality for a unital completely positive map that annihilates the products $\gamma_i\gamma_j$ with $i\ne j$ (Lemma~\ref{lem:L}). Remark~\ref{rem:pauli} compares this with the three Pauli matrices on $\C^2$.

The same structure yields a statement in which only $\Psi$ is restricted.

\begin{corollary}\label{cor:sn2}
Let $\Psi\colon\M_k\to\M_4$ be a spin-factor map, and let $\Phi\colon\M_m\to\M_k$ be completely positive with Kraus operators of rank at most two. Then $\Psi\circ\Phi$ is entanglement breaking. In particular, $\Psi\circ\Phi$ is entanglement breaking for every completely positive $\Phi\colon\M_2\to\M_k$, and for every PPT map $\Phi\colon\M_3\to\M_3$.
\end{corollary}

For the last statement we use that PPT states on $\C^3\otimes\C^3$ have Schmidt number at most two, which is the dual form of the theorem of Yang, Leung and Tang that $2$-positive maps $\M_3\to\M_3$ are decomposable \cite{YLT16}. In the notation $(m,k,n)$ for compositions $\M_m\to\M_k\to\M_n$, Corollary~\ref{cor:sn2} covers the cases $(2,k,4)$ and $(3,3,4)$, in which only $\Psi$ needs to be a spin-factor map; passing to adjoints yields $(4,k,2)$ and $(4,3,3)$, in which only $\Phi$ does. For these dimensions the conjecture itself is known \cite{LQ26,Hen26b}; there the corollary adds the maps with Kraus operators of rank at most two that are not PPT. Correia treats spin factors on the intermediate algebra: for $\M_m\to\M_4\to\M_n$, the composition of two PPT maps is entanglement breaking when the range of $\Phi$, or that of $\Psi^{*}$, lies in a congruence of $\cS_\C$ \cite[Theorem~A]{Cor26}. For $k\le 3$, Theorem~\ref{thm:main} can also be deduced from Corollary~\ref{cor:sn2} (Remark~\ref{rem:smallk}). For comparison, An and Lee showed that for maps on $\M_3$, $\Psi\circ\Phi$ and $\Phi\circ\Psi$ are entanglement breaking for all completely positive $\Phi$ with Kraus operators of rank at most two exactly when the Choi matrix of $\Psi$ is $1$-undistillable \cite{AL26}.

Maps on matrix algebras that factor through Lorentz cones were studied by Aubrun and M\"uller-Hermes in connection with entanglement annihilation \cite{AMH22}; their examples include a Breuer--Hall map and the projections onto spin factors, such as the map $\Pi$ in Example~\ref{ex:entangled}. In the language of matrix convex sets, \eqref{eq:lemmaL} says that the free spectrahedron of a single irreducible tuple of five anticommuting Hermitian unitaries lies in the matrix ball. Evert and Passer proved this inclusion for the universal tuple, where the defining inequality is two-sided and can be squared \cite[Proposition~2.14]{EP26}. For a single irreducible tuple of five matrices, however, the defining inequality is only one-sided, and the proof of Lemma~\ref{lem:L} uses complete positivity instead of squaring.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}
We write $\M_n$ for the complex $n\times n$ matrices, $\Herm_n$ for the Hermitian ones, $A\succeq 0$ for positive semidefinite $A$, and $E_{ij}$ for the matrix units. The trace inner product is $\ip{A}{B}=\Tr(A^{\dagger}B)$. The adjoint $\Phi^{*}$ of a linear map $\Phi\colon\M_m\to\M_n$ is defined by $\ip{\Phi^{*}(B)}{A}=\ip{B}{\Phi(A)}$. A map is completely positive if and only if $C_\Phi\succeq 0$ \cite{Cho75}. Then $\Phi^{*}$ is completely positive as well. The map $\Phi$ is completely copositive if and only if the partial transpose $C_\Phi^{\Gamma}=\sum_{i,j}E_{ij}\otimes\Phi(E_{ij})^{T}$ is positive semidefinite. An operator on $\C^m\otimes\C^n$ is separable if it is a sum of operators $P\otimes Q$ with $P,Q\succeq 0$. More generally, the Schmidt number of a positive semidefinite operator $W$ is the least $r$ such that $W$ is a sum of operators $\ket{w}\bra{w}$ with vectors $w$ of Schmidt rank at most $r$. Separability and the Schmidt number are preserved by local congruences $W\mapsto(A\otimes B)W(A\otimes B)^{\dagger}$ with invertible $A$ and $B$.

For linear maps $\Phi\colon\M_4\to\M_k$ and $\Psi\colon\M_k\to\M_4$, expanding $\Phi(E_{xy})$ in matrix units gives
\begin{equation}\label{eq:link}
C_{\Psi\circ\Phi}=\sum_{a,b=1}^{k}\overline{\Phi^{*}(E_{ab})}\otimes\Psi(E_{ab}),
\end{equation}
where the bar denotes entrywise complex conjugation. We write $\rho=\sum_{a,b}E_{ab}\otimes\overline{\Phi^{*}(E_{ab})}=\overline{C_{\Phi^{*}}}$ and $\sigma=\sum_{a,b}E_{ab}\otimes\Psi(E_{ab})=C_\Psi$. Both are operators on $\C^k\otimes\C^4$. They are positive semidefinite when $\Phi$ and $\Psi$ are completely positive. We call the $4\times 4$ blocks $\rho_{ab}=\overline{\Phi^{*}(E_{ab})}$ and $\sigma_{ab}=\Psi(E_{ab})$ the \emph{outer blocks}. By \eqref{eq:link}, $C_{\Psi\circ\Phi}=\sum_{a,b}\rho_{ab}\otimes\sigma_{ab}$. Similarly, $C_\Phi=\sum_{a,b}\rho_{ab}\otimes E_{ab}$ is $\rho$ with the tensor factors swapped.

\subsection{The spin factor}\label{sec:spin}
Let $\gamma_1,\dots,\gamma_5$ satisfy \eqref{eq:clifford}. They generate a representation of the complex Clifford algebra on five generators on $\C^4$, which is irreducible because the irreducible representations of this algebra have dimension four. The element $c=\gamma_1\gamma_2\gamma_3\gamma_4\gamma_5$ commutes with each $\gamma_i$ and satisfies $c^2=I$, so $c=\pm I$ by Schur's lemma. We use the following standard facts.

\begin{enumerate}[label=(S\arabic*),leftmargin=*]
\item\label{S:trace} $\Tr(\gamma_\mu\gamma_\nu)=4\delta_{\mu\nu}$ for $0\le\mu,\nu\le 5$. A product of between one and four distinct generators is traceless: for one or two generators this follows from the anticommutation relations and the cyclicity of the trace. Since $c=\pm I$, a product of three or four distinct generators equals $\pm$ a product of the remaining two or one. In particular $\gamma_0,\dots,\gamma_5$ is a basis of $\cS_\C$, and $\Tr(\gamma_\mu\gamma_i\gamma_j)=0$ for all $\mu$ and all $i\ne j$.
\item\label{S:cone} For $x\in\R^6$ the matrix $\sum_\mu x_\mu\gamma_\mu$ has the eigenvalues $x_0\pm|\vec x|$, each twice, where $\vec x=(x_1,\dots,x_5)$. Hence $\sum_\mu x_\mu\gamma_\mu\succeq 0$ if and only if $x$ lies in the Lorentz cone $L=\{x\in\R^6:x_0\ge|\vec x|\}$.
\item\label{S:unique} Two $5$-tuples of Hermitian matrices on $\C^4$ satisfying \eqref{eq:clifford} are unitarily equivalent if and only if their products $\gamma_1\cdots\gamma_5$ coincide. Replacing a tuple by its negative changes the sign of the product, so any two spin factors of this form are unitarily equivalent. The tuple $(\gamma_i^{T})$ also satisfies \eqref{eq:clifford}. Its product is $\gamma_1^{T}\cdots\gamma_5^{T}=(\gamma_5\cdots\gamma_1)^{T}=c^{T}=c$, since reversing the order of five anticommuting factors takes ten transpositions and $c=\pm I$. Consequently, there is a unitary $V$ with $V\gamma_\mu V^{\dagger}=\gamma_\mu^{T}$ for all $\mu$, so that $Y^{T}=VYV^{\dagger}$ for all $Y\in\cS_\C$.
\item\label{S:lift} Let $\SOp$ be the identity component of the Lorentz group of the form $\eta=\mathrm{diag}(1,-1,-1,-1,-1,-1)$. For every $\Lambda\in\SOp$ there is $g\in\GL$ with $g\gamma_\mu g^{\dagger}=\sum_\nu\Lambda_{\nu\mu}\gamma_\nu$ for all $\mu$. Indeed, $\exp(t\gamma_i/2)$ acts on $\cS$ as the boost in the $(0,i)$-plane with rapidity $t$. The unitary $\exp(t\gamma_i\gamma_j/2)$ acts as a rotation by the angle $t$ in the $(i,j)$-plane. These one-parameter groups generate $\SOp$.
\end{enumerate}

For a real $6\times 6$ matrix $X$ put
\[
\op(X)=\sum_{\mu,\nu=0}^{5}X_{\mu\nu}\,\gamma_\mu\otimes\gamma_\nu\in\M_4\otimes\M_4 .
\]
This map is injective by \ref{S:trace}. If $g$ and $h$ realize $\Lambda_1,\Lambda_2\in\SOp$ as in \ref{S:lift}, then
\begin{equation}\label{eq:covariance}
(g\otimes h)\,\op(X)\,(g\otimes h)^{\dagger}=\op(\Lambda_1X\Lambda_2^{T}).
\end{equation}

\begin{lemma}\label{lem:diag}
The matrices $\gamma_i\otimes\gamma_i$, $1\le i\le 5$, commute pairwise. Their joint eigenspaces are one-dimensional and are indexed by the sixteen sign vectors $s\in\{\pm1\}^5$ with $s_1s_2s_3s_4s_5=1$. Consequently, for $x\in\R^6$,
\begin{enumerate}[label=(\alph*)]
\item\label{d:even} the eigenvalues of $\op(\mathrm{diag}(x))$ are $x_0+\ip{s}{\vec x}$, one for each such $s$;
\item\label{d:odd} the eigenvalues of $\op(\mathrm{diag}(x)\eta)$ are $x_0+\ip{s}{\vec x}$, one for each $s\in\{\pm1\}^5$ with $s_1s_2s_3s_4s_5=-1$;
\item\label{d:vec} if $\xi_s$ is a unit vector in the joint eigenspace for $s$, then $\bra{\xi_s}\gamma_\mu\otimes\gamma_\nu\ket{\xi_s}=\delta_{\mu\nu}s_\mu$, with $s_0=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $i\ne j$ the factors $\gamma_i\gamma_j=-\gamma_j\gamma_i$ in $(\gamma_i\otimes\gamma_i)(\gamma_j\otimes\gamma_j)=\gamma_i\gamma_j\otimes\gamma_i\gamma_j$ contribute two signs, so the matrices commute. Their product is $c\otimes c=I$, so each joint eigenvalue vector $s$ satisfies $s_1\cdots s_5=1$. For such $s$ the projection onto the joint eigenspace is $P_s=2^{-5}\sum_{A}s_A\gamma_A\otimes\gamma_A$, where $A$ runs over the subsets of $\{1,\dots,5\}$, $s_A=\prod_{i\in A}s_i$, and $\gamma_A$ is the ordered product of the $\gamma_i$ with $i\in A$. By \ref{S:trace} only $A=\emptyset$ and $A=\{1,\dots,5\}$ contribute to the trace, so $\Tr P_s=2^{-5}(16+16)=1$. This proves the first statement and \ref{d:even}. Part \ref{d:odd} follows from \ref{d:even}, since $\mathrm{diag}(x)\eta=\mathrm{diag}(x_0,-\vec x)$ and $s\mapsto -s$ exchanges the two parities. For \ref{d:vec}, let $\mu\ne\nu$. If one of the indices is $0$ and the other is $j$, then $\gamma_\mu\otimes\gamma_\nu$ anticommutes with $\gamma_i\otimes\gamma_i$ for any $i\ne j$. If $\mu=i$ and $\nu=j$ are both nonzero, it anticommutes with $\gamma_i\otimes\gamma_i$. An operator that anticommutes with a Hermitian unitary has zero expectation in each of its eigenvectors. The diagonal entries are $1$ for $\mu=\nu=0$ and $s_i$ for $\mu=\nu=i$.
\end{proof}

\subsection{Lorentz cones}
Let $\Sep\subset\R^{6\times 6}$ be the closed convex cone generated by the matrices $ab^{T}$ with $a,b\in L$, and let $\Pos$ be the cone of matrices $X$ with $a^{T}Xb\ge 0$ for all $a,b\in L$, that is, the linear maps that take $L$ into $L$. The group $\SOp\times\SOp$ acts on both cones by $X\mapsto\Lambda_1X\Lambda_2^{T}$. We use three facts from Hildebrand's paper \cite{Hil07}, citing its numbered results from the preprint version \cite{Hil05}.

\begin{enumerate}[label=(H\arabic*),leftmargin=*]
\item\label{H:int} $X$ lies in the interior of $\Pos$ if and only if $Xb$ lies in the interior of $L$ for every nonzero $b\in L$ \cite[Lemma~3.5]{Hil05}.
\item\label{H:svd} For every $X$ in the interior of $\Pos$ there are $\Lambda_1,\Lambda_2\in\SOp$ such that $\Lambda_1X\Lambda_2^{T}$ is diagonal \cite[Corollary~3.7]{Hil05}.
\item\label{H:diag} A diagonal matrix $D$ lies in $\Sep$ if and only if $D_{00}\ge\sum_{i=1}^{5}|D_{ii}|$ \cite[Lemma~3.12]{Hil05}.
\end{enumerate}

The next proposition is the case of two six-dimensional Lorentz cones in Hildebrand's linear matrix inequality for $\Sep$ \cite[Theorem~4.11]{Hil05}. We include the short derivation in our notation.

\begin{proposition}\label{prop:hildebrand}
A matrix $X\in\R^{6\times 6}$ lies in $\Sep$ if and only if $\op(X)\succeq 0$ and $\op(X\eta)\succeq 0$.
\end{proposition}

\begin{proof}
For $a,b\in L$ put $A=\sum_\mu a_\mu\gamma_\mu$ and $B=\sum_\nu b_\nu\gamma_\nu$. Then $\op(ab^{T})=A\otimes B$ and $\op(ab^{T}\eta)=A\otimes\tilde B$ with $\tilde B=b_0I-\sum_i b_i\gamma_i$. All three matrices are positive semidefinite by \ref{S:cone}, which proves the forward implication.

Conversely, suppose $\op(X)\succeq 0$ and $\op(X\eta)\succeq 0$. We first assume that $\op(X)$ is positive definite. For nonzero $a,b\in L$ we have $16\,a^{T}Xb=\Tr\bigl(\op(X)(A\otimes B)\bigr)>0$ by \ref{S:trace}, since $A\otimes B$ is nonzero and positive semidefinite. So $X$ maps $L\setminus\{0\}$ into the interior of $L$, which places $X$ in the interior of $\Pos$ by \ref{H:int}. By \ref{H:svd} there are $\Lambda_1,\Lambda_2\in\SOp$ such that $D=\Lambda_1X\Lambda_2^{T}$ is diagonal. By \eqref{eq:covariance}, $\op(D)$ is congruent to $\op(X)$. Since $\eta\Lambda_2\eta\in\SOp$ and $D\eta=\Lambda_1(X\eta)(\eta\Lambda_2\eta)^{T}$, also $\op(D\eta)$ is congruent to $\op(X\eta)$. Since both are positive semidefinite, Lemma~\ref{lem:diag} yields $D_{00}+\ip{s}{\vec d}\ge 0$ for all $s\in\{\pm1\}^5$, where $\vec d=(D_{11},\dots,D_{55})$. Choosing $s_i=-\mathrm{sign}(D_{ii})$ shows $D_{00}\ge\sum_i|D_{ii}|$. Then $D\in\Sep$ by \ref{H:diag}, and $X=\Lambda_1^{-1}D\Lambda_2^{-T}\in\Sep$. In general, $X+\varepsilon e_0e_0^{T}$ satisfies both conditions with $\op(X+\varepsilon e_0e_0^T)=\op(X)+\varepsilon I\succ 0$ and hence lies in $\Sep$. Since $\Sep$ is closed, $X\in\Sep$.
\end{proof}

\section{A matrix Lorentz inequality}\label{sec:lemma}

Let $\cF_k$ be the set of tuples $F=(F_0,\dots,F_5)$ of Hermitian $k\times k$ matrices such that
\[
\rho_F=\sum_{\mu=0}^{5}F_\mu\otimes\gamma_\mu\succeq 0\quad\text{on }\C^k\otimes\C^4 .
\]
The outer blocks of $\rho_F$ lie in $\cS_\C$. Conversely, a positive semidefinite operator on $\C^k\otimes\C^4$ whose outer blocks lie in $\cS_\C$ equals $\rho_F$ for a unique $F\in\cF_k$, by \ref{S:trace}. By \ref{S:unique}, $\rho_F^{\Gamma}=(I\otimes V)\rho_F(I\otimes V)^{\dagger}\succeq 0$, where $\Gamma$ is the partial transpose on $\C^4$. This identity characterizes the operators with outer blocks in $\cS_\C$. Indeed, if $\rho^{\Gamma}=(I\otimes V)\rho(I\otimes V)^{\dagger}$ for an operator $\rho$ on $\C^k\otimes\C^4$, then its outer blocks are fixed by the linear map $\tau(Y)=V^{\dagger}Y^{T}V$ on $\M_4$. This map fixes each $\gamma_\mu$ and maps $\gamma_i\gamma_j$ to $\gamma_j\gamma_i=-\gamma_i\gamma_j$. The matrices $\gamma_\mu$ and $\gamma_i\gamma_j$ with $i<j$ are pairwise orthogonal by \ref{S:trace} and hence form a basis of $\M_4$. Thus $\cS_\C$ is the fixed space of $\tau$. With $V$ replaced by the identity, the identity $\rho^{\Gamma}=\rho$ defines the operators that are invariant under partial transposition. Chiribella, Davidson, Paulsen and Rahaman studied the maps with such Choi matrices and the corresponding analogue of the PPT$^2$ conjecture \cite{CDPR23}.

\begin{lemma}\label{lem:L}
Let $F\in\cF_k$ with $F_0\succ 0$. Then
\[
\sum_{j=1}^{5}F_jF_0^{-1}F_j\preceq F_0 .
\]
\end{lemma}

\begin{proof}
Put $\hat F_\mu=F_0^{-1/2}F_\mu F_0^{-1/2}$ and $\hat\rho=\frac14(F_0^{-1/2}\otimes I)\rho_F(F_0^{-1/2}\otimes I)=\frac14\sum_\mu\hat F_\mu\otimes\gamma_\mu$. Then $\hat\rho\succeq 0$, $\hat\rho^{\Gamma}\succeq 0$ and $\hat F_0=I$. Define $\Theta\colon\M_4\to\M_k$ by
\[
\Theta(W)=\Tr_2\bigl[\hat\rho\,(I\otimes W)\bigr]=\Tr_2\bigl[\hat\rho^{\Gamma}(I\otimes W^{T})\bigr],
\]
where $\Tr_2$ is the partial trace over $\C^4$. If $\hat\rho^{\Gamma}=\sum_t\ket{z_t}\bra{z_t}$ with $\ket{z_t}=\sum_{a,x}(M_t)_{ax}\ket{a}\otimes\ket{x}$, then $\Theta(W)=\sum_tM_tWM_t^{\dagger}$, so $\Theta$ is completely positive. By \ref{S:trace}, $\Theta(\gamma_\mu)=\hat F_\mu$ for all $\mu$. In particular $\Theta(I)=I$, and
\[
\Theta(\gamma_i\gamma_j)=\tfrac14\sum_\mu\hat F_\mu\Tr(\gamma_\mu\gamma_i\gamma_j)=0\qquad(i\ne j).
\]
Let $\Theta_5=\id_5\otimes\Theta$, which is unital and completely positive on $\M_5\otimes\M_4$, and let $N=\sum_{j=1}^5E_{1j}\otimes\gamma_j$. By Stinespring's theorem \cite{Sti55}, $\Theta_5(W)=U^{\dagger}\pi(W)U$ for a $*$-representation $\pi$ and an isometry $U$, so $\Theta_5(N)^{\dagger}\Theta_5(N)=U^{\dagger}\pi(N)^{\dagger}UU^{\dagger}\pi(N)U\preceq\Theta_5(N^{\dagger}N)$, which is the Kadison--Schwarz inequality \cite{Kad52}. Here $N^{\dagger}N=\sum_{i,j}E_{ij}\otimes\gamma_i\gamma_j$, so $\Theta_5(N^{\dagger}N)=I_5\otimes I_k$. On the other side, $\Theta_5(N)^{\dagger}\Theta_5(N)=\sum_{i,j}E_{ij}\otimes\hat F_i\hat F_j=R^{\dagger}R$ for the row $R=(\hat F_1,\dots,\hat F_5)$. Thus $\|R\|\le 1$, so $RR^{\dagger}=\sum_j\hat F_j^2\preceq I$. Conjugating by $F_0^{1/2}$ gives the claim.
\end{proof}

\begin{remark}\label{rem:pauli}
The proof of Lemma~\ref{lem:L} uses two properties of $\gamma_1,\dots,\gamma_5$. By \ref{S:unique}, $\hat\rho^{\Gamma}\succeq 0$, so $\Theta$ is completely positive. The products $\gamma_i\gamma_j$ with $i\ne j$ are orthogonal to $\cS$, so $\Theta_5(N^{\dagger}N)=I_5\otimes I_k$. Both properties fail for the Pauli matrices $X,Y,Z$ on $\C^2$: transposition acts on $\mathrm{span}_\R\{X,Y,Z\}$ as a reflection, which is not induced by a unitary, and $XY=iZ$. The analogue of the lemma fails as well: $I\otimes I-X\otimes X-Y\otimes Y-Z\otimes Z$ is four times the projection onto the antisymmetric subspace of $\C^2\otimes\C^2$, while $X^2+Y^2+Z^2=3I$. The partial transpose of this operator is not positive semidefinite, however, and with positive partial transpose the analogue holds, by a different argument. Let $\rho=I\otimes I+\sum_jF_j\otimes\sigma_j$ with $(\sigma_1,\sigma_2,\sigma_3)=(X,Y,Z)$ satisfy $\rho\succeq 0$ and $\rho^{\Gamma}\succeq 0$. Conjugation by $I\otimes Y$ maps $\rho^{\Gamma}$ to $I\otimes I-\sum_jF_j\otimes\sigma_j$, so $-I\preceq\sum_jF_j\otimes\sigma_j\preceq I$. Squaring and applying $\frac12\Tr_2$ gives $\sum_jF_j^2\preceq I$, as in \cite[Proposition~2.14]{EP26}. For $\gamma_1,\dots,\gamma_5$ there is no such change of sign, since a unitary that anticommutes with all five would anticommute with $c=\pm I$.
\end{remark}

\begin{proposition}\label{prop:cpi}
For all $F,G\in\cF_k$,
\[
\sum_{i=1}^{5}\Tr(F_iG_i)\le\Tr(F_0G_0).
\]
\end{proposition}

\begin{proof}
Adding $\varepsilon I$ to $F_0$ and $G_0$ keeps both tuples in $\cF_k$, so by continuity we may assume $F_0,G_0\succ 0$. Put $A_i=F_0^{-1/2}F_iG_0^{1/2}$ and $B_i=G_0^{-1/2}G_iF_0^{1/2}$. Then $\Tr(F_iG_i)=\Tr(A_iB_i)$. By the Cauchy--Schwarz inequality,
\[
\sum_i\Tr(F_iG_i)\le\Bigl(\sum_i\Tr(A_iA_i^{\dagger})\Bigr)^{1/2}\Bigl(\sum_i\Tr(B_i^{\dagger}B_i)\Bigr)^{1/2}.
\]
By Lemma~\ref{lem:L}, $\sum_i\Tr(A_iA_i^{\dagger})=\Tr\bigl(G_0\sum_iF_iF_0^{-1}F_i\bigr)\le\Tr(G_0F_0)$. In the same way, $\sum_i\Tr(B_i^{\dagger}B_i)=\Tr\bigl(F_0\sum_iG_iG_0^{-1}G_i\bigr)\le\Tr(F_0G_0)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{Normal form}
Let $\Phi$ and $\Psi$ be as in Theorem~\ref{thm:main}, with $\Phi^{*}(\M_k)\subseteq T_1\cS_\C T_1^{\dagger}$ and $\Psi(\M_k)\subseteq T_2\cS_\C T_2^{\dagger}$. The outer blocks of $\rho=\overline{C_{\Phi^{*}}}$ lie in $\overline{T_1}\,\overline{\cS_\C}\,\overline{T_1}^{\dagger}$. The tuple $(\overline{\gamma_i})$ also satisfies \eqref{eq:clifford}, so by \ref{S:unique} there is a unitary $V_1$ with $\overline{\cS_\C}=V_1\cS_\C V_1^{\dagger}$. With $A=(\overline{T_1}V_1)^{-1}$ and $B=T_2^{-1}$, the operators $\rho'=(I\otimes A)\rho(I\otimes A)^{\dagger}$ and $\sigma'=(I\otimes B)\sigma(I\otimes B)^{\dagger}$ are positive semidefinite with outer blocks in $\cS_\C$. So $\rho'=\rho_F$ and $\sigma'=\rho_G$ for some $F,G\in\cF_k$. Since $\rho_F^{\Gamma}\succeq 0$ and $\rho_G^{\Gamma}\succeq 0$, the operators $\rho^{\Gamma}$ and $\sigma^{\Gamma}$ are positive semidefinite, so $\Phi^{*}$ and $\Psi$, and hence $\Phi$, are completely copositive. This proves the first claim of Theorem~\ref{thm:main}.

By \eqref{eq:link}, $(A\otimes B)C_{\Psi\circ\Phi}(A\otimes B)^{\dagger}=\sum_{a,b}\rho'_{ab}\otimes\sigma'_{ab}$. Expanding the blocks in the basis $\gamma_\mu$, we obtain
\begin{equation}\label{eq:X}
(A\otimes B)C_{\Psi\circ\Phi}(A\otimes B)^{\dagger}=\op(X(F,G)),\qquad X(F,G)_{\mu\nu}=\Tr\bigl(F_\mu G_\nu^{T}\bigr).
\end{equation}
It therefore suffices to show that $\op(X(F,G))$ is separable for all $F,G\in\cF_k$. If $X(F,G)=\sum_ta_tb_t^{T}$ with $a_t,b_t\in L$, then $\op(X(F,G))=\sum_tA_t\otimes B_t$ with $A_t=\sum_\mu(a_t)_\mu\gamma_\mu\succeq 0$ and $B_t=\sum_\nu(b_t)_\nu\gamma_\nu\succeq 0$. So it suffices to show $X(F,G)\in\Sep$. The operator $\op(X(F,G))$ is congruent to the Choi matrix of the completely positive map $\Psi\circ\Phi$, hence positive semidefinite. By Proposition~\ref{prop:hildebrand}, Theorem~\ref{thm:main} follows from the next proposition.

\begin{proposition}\label{prop:reduction}
For all $F,G\in\cF_k$, $\op(X(F,G)\eta)\succeq 0$.
\end{proposition}

\subsection{The dual cone}
Let $\cP=\{Y\in\R^{6\times6}:\op(Y)\succeq 0\}$ and let $\cP^{*}=\{Z:\Tr(Y^{T}Z)\ge 0\text{ for all }Y\in\cP\}$ be its dual cone. Since $\cP$ is closed and convex, $Y\in\cP$ if and only if $\Tr(Y^{T}Z)\ge0$ for all $Z\in\cP^{*}$.

\begin{lemma}\label{lem:dual}
\begin{enumerate}[label=(\alph*)]
\item\label{du:inv} $\cP$ and $\cP^{*}$ are invariant under $Y\mapsto\Lambda_1Y\Lambda_2^{T}$ for $\Lambda_1,\Lambda_2\in\SOp$.
\item\label{du:diag} A diagonal matrix lies in $\cP^{*}$ if and only if it is a nonnegative combination of the matrices $\mathrm{diag}(1,s)$ with $s\in\{\pm1\}^5$ and $s_1s_2s_3s_4s_5=1$.
\item\label{du:int} Every $Z$ in the interior of $\cP^{*}$ equals $\Lambda_1D\Lambda_2^{T}$ for some $\Lambda_1,\Lambda_2\in\SOp$ and some diagonal $D\in\cP^{*}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{du:inv} The invariance of $\cP$ follows from \eqref{eq:covariance}. Since the transpose of a matrix in $\SOp$ is again in $\SOp$, the identity $\Tr(Y^{T}\Lambda_1Z\Lambda_2^{T})=\Tr((\Lambda_1^{T}Y\Lambda_2)^{T}Z)$ implies the invariance of $\cP^{*}$.

\ref{du:diag} For every $Y$, $\Tr(Y^{T}Z_\xi)=\bra{\xi}\op(Y)\ket{\xi}$, where $(Z_\xi)_{\mu\nu}=\bra\xi\gamma_\mu\otimes\gamma_\nu\ket\xi$. So $Z_\xi\in\cP^{*}$ for all vectors $\xi$. In particular $\mathrm{diag}(1,s)=Z_{\xi_s}\in\cP^{*}$ for even $s$ by Lemma~\ref{lem:diag}\ref{d:vec}. Conversely, let $\mathrm{diag}(d)\in\cP^{*}$. By Lemma~\ref{lem:diag}\ref{d:even}, $\mathrm{diag}(x)\in\cP$ whenever $x_0+\ip{s}{\vec x}\ge0$ for all even $s$. For such $x$ we get $\ip{x}{d}\ge0$. By Farkas' lemma, $d$ is a nonnegative combination of the vectors $(1,s)$ with $s$ even.

\ref{du:int} If $a,b\in L$, then $ab^{T}\in\cP$ by the proof of Proposition~\ref{prop:hildebrand}, so every $Z\in\cP^{*}$ satisfies $a^{T}Zb\ge0$. Hence $\cP^{*}\subseteq\Pos$, and interior points of $\cP^{*}$ are interior points of $\Pos$. By \ref{H:svd} there are $\Lambda_1,\Lambda_2\in\SOp$ with $D=\Lambda_1^{-1}Z\Lambda_2^{-T}$ diagonal. By \ref{du:inv}, $D\in\cP^{*}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:reduction}}
Fix $F,G\in\cF_k$ and write $X=X(F,G)$. Since $\op$ is injective, the cone $\cP$ contains no line. Therefore $\cP^{*}$ has nonempty interior and is the closure of its interior. It suffices to show $\Tr(\eta X^{T}Z)\ge 0$, that is, $\Tr((X\eta)^{T}Z)\ge0$, for every $Z$ in the interior of $\cP^{*}$. By Lemma~\ref{lem:dual}, $Z=\sum_sc_s\Lambda_1\mathrm{diag}(1,s)\Lambda_2^{T}$ with $c_s\ge 0$, the sum running over even $s$. For each term,
\[
\Tr\bigl((X\eta)^{T}\Lambda_1\mathrm{diag}(1,s)\Lambda_2^{T}\bigr)=\Tr\bigl((\Lambda_1^{T}X\Lambda_3\,\eta)^{T}\mathrm{diag}(1,s)\bigr),\qquad\Lambda_3=\eta\Lambda_2\eta\in\SOp,
\]
since $\eta\Lambda_2=\Lambda_3\eta$. Let $g,h\in\GL$ realize $\Lambda_1^{T}$ and $\Lambda_3^{T}$ as in \ref{S:lift}. The operators $(I\otimes g)\rho_F(I\otimes g)^{\dagger}$ and $(I\otimes h)\rho_G(I\otimes h)^{\dagger}$ are positive semidefinite with outer blocks in $\cS_\C$, so they equal $\rho_{F'}$ and $\rho_{G'}$ with $F'=\Lambda_1^{T}F$ and $G'=\Lambda_3^{T}G$. Here $(\Lambda F)_\nu=\sum_\mu\Lambda_{\nu\mu}F_\mu$, and $X(F',G')=\Lambda_1^{T}X\Lambda_3$. The term above therefore equals
\[
X(F',G')_{00}-\sum_{i=1}^{5}s_i\,X(F',G')_{ii}.
\]
Since $s$ is even, the set of indices $i$ with $s_i=-1$ splits into pairs $\{i,j\}$. For each pair, conjugation by the unitary $\gamma_i\gamma_j$ changes the signs of $\gamma_i$ and $\gamma_j$ and fixes the other $\gamma_\mu$. Let $u$ be the product of these unitaries. Then $(I\otimes u)\rho_{G'}(I\otimes u)^{\dagger}=\rho_{G''}$ with $G''_0=G'_0$ and $G''_i=s_iG'_i$. The term equals $X(F',G'')_{00}-\sum_iX(F',G'')_{ii}$. Finally, the full transpose of $\rho_{G''}^{\Gamma}\succeq0$ is $\sum_\mu G''^{T}_\mu\otimes\gamma_\mu$, so the tuple $(G''^{T}_\mu)_\mu$ lies in $\cF_k$. Proposition~\ref{prop:cpi} applied to $F'$ and this tuple gives
\[
X(F',G'')_{00}-\sum_{i=1}^{5}X(F',G'')_{ii}=\Tr\bigl(F'_0G''^{T}_0\bigr)-\sum_{i=1}^{5}\Tr\bigl(F'_iG''^{T}_i\bigr)\ge 0 .
\]
Hence every term is nonnegative, which proves Proposition~\ref{prop:reduction} and Theorem~\ref{thm:main}.\qed

\section{Kraus operators of rank two}\label{sec:sn2}

\begin{proposition}\label{prop:qubit}
Let $T\in\GL$. Every positive semidefinite operator on $\C^2\otimes\C^4$ whose outer blocks lie in $T\cS_\C T^{\dagger}$ is separable.
\end{proposition}

\begin{proof}
After the congruence by $I\otimes T^{-1}$ the operator is $W=\sum_{a=0}^{3}\sum_{\mu=0}^{5}X_{a\mu}\sigma_a\otimes\gamma_\mu$ with $X\in\R^{4\times6}$, where $\sigma_0=I$ and $\sigma_1,\sigma_2,\sigma_3$ are the Pauli matrices. Let $L_4\subset\R^4$ be the Lorentz cone. For $a\in L_4$ and $b\in L$ we have $8\,a^{T}Xb=\Tr\bigl(W(\sum_\alpha a_\alpha\sigma_\alpha\otimes\sum_\mu b_\mu\gamma_\mu)\bigr)\ge 0$, so $X$ maps $L$ into $L_4$. Replacing $X$ by $X+\varepsilon e_0e_0^{T}$, which replaces $W$ by $W+\varepsilon I$, we may assume $W\succ0$, as in the proof of Proposition~\ref{prop:hildebrand}. Then the trace above is positive for nonzero $a$ and $b$. So $Xb$ lies in the interior of $L_4$ for all nonzero $b\in L$, and $X$ is an interior point of the cone of maps from $L$ to $L_4$ \cite[Lemma~3.5]{Hil05}. Hildebrand's diagonalization \cite[Corollary~3.7]{Hil05} provides $\Lambda\in\mathrm{SO}^{+}(1,3)$ and $\Lambda'\in\SOp$ such that $D=\Lambda X\Lambda'^{T}$ is diagonal, $D=\sum_{a=0}^{3}d_ae_ae_a^{T}$. The group $\mathrm{SL}_2(\C)$ acts on $\mathrm{span}_\R\{\sigma_a\}$ by congruence through $\mathrm{SO}^{+}(1,3)$, so $\sum_a d_a\sigma_a\otimes\gamma_a$ is congruent to $W$ and positive semidefinite. The three matrices $\sigma_i\otimes\gamma_i$, $i=1,2,3$, are commuting Hermitian unitaries. Each product of a nonempty subset of them is traceless. For subsets of size one or two the Pauli factor is traceless, while $\sigma_1\sigma_2\sigma_3\otimes\gamma_1\gamma_2\gamma_3=iI\otimes\gamma_1\gamma_2\gamma_3$ is traceless by \ref{S:trace}. As in Lemma~\ref{lem:diag}, all sign vectors in $\{\pm1\}^3$ occur as joint eigenvalues, so $d_0+\sum_{i=1}^3s_id_i\ge0$ for all $s$, that is, $d_0\ge\sum_i|d_i|$. By \cite[Lemma~3.12]{Hil05}, $D$ is a sum of matrices $ab^{T}$ with $a\in L_4$ and $b\in L$. Hence so is $X$, and $W$ is separable. Closedness of the separable cone handles the limit $\varepsilon\to0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sn2}]
Write $\Phi=\sum_tK_t(\cdot)K_t^{\dagger}$ with $\mathrm{rank}\,K_t\le 2$, so that $\Psi\circ\Phi=\sum_t\Psi\circ\mathrm{Ad}_{K_t}$, and fix one term $K=\sum_{j=1}^{2}\ket{u_j}\bra{v_j}$ with $u_j\in\C^k$ and $v_j\in\C^m$. A direct computation gives
\[
C_{\Psi\circ\mathrm{Ad}_K}=\sum_{j,l=1}^{2}\ket{\overline{v_j}}\bra{\overline{v_l}}\otimes\Psi\bigl(\ket{u_j}\bra{u_l}\bigr).
\]
This operator is positive semidefinite, it is supported on $\mathrm{span}\{\overline{v_1},\overline{v_2}\}\otimes\C^4$, and its outer blocks with respect to an orthonormal basis of this span lie in $\Psi(\M_k)\subseteq T\cS_\C T^{\dagger}$. By Proposition~\ref{prop:qubit} it is separable, and so is the sum over $t$.

Every completely positive map on $\M_2$ has Kraus operators of rank at most two. If $\Phi\colon\M_3\to\M_3$ is PPT, then $C_\Phi$ is a PPT state on $\C^3\otimes\C^3$, which has Schmidt number at most two \cite{YLT16}. Then $C_\Phi=\sum_t\ket{w_t}\bra{w_t}$ with vectors $w_t$ of Schmidt rank at most two, which correspond to Kraus operators of rank at most two.
\end{proof}

\begin{remark}\label{rem:smallk}
For $k\le 3$, Theorem~\ref{thm:main} also follows from Corollary~\ref{cor:sn2}. Let $F\in\cF_k$, and let $P$ be a projection of rank two on $\C^k$. The compression $(P\otimes I)\rho_F(P\otimes I)$, viewed as an operator on $P\C^k\otimes\C^4$, is positive semidefinite with outer blocks in $\cS_\C$, hence separable by Proposition~\ref{prop:qubit}. For $k\le 2$ this shows that $\rho_F$ is separable. For $k=3$, a lemma of Chen, Yang and Tang \cite[Lemma~15(i)]{CYT17} shows that $\rho_F$ has Schmidt number at most two. In the setting of Theorem~\ref{thm:main}, $C_\Phi$ is $\rho$ with the tensor factors swapped, and $\rho$ is a local congruence of some $\rho_F$ (Section~\ref{sec:proof}). So $\Phi$ has Kraus operators of rank at most two, and Corollary~\ref{cor:sn2} applies. We do not know whether $\rho_F$ has Schmidt number at most two for all $k$. If it does, Theorem~\ref{thm:main} is a special case of Corollary~\ref{cor:sn2}.
\end{remark}

\section{An example}\label{sec:example}

\begin{example}\label{ex:entangled}
Take $(\gamma_1,\dots,\gamma_5)=(X\otimes I,\,Y\otimes I,\,Z\otimes X,\,Z\otimes Y,\,Z\otimes Z)$ and
\[
\rho_0=\tfrac{1}{48}\op\bigl(\mathrm{diag}(3,1,1,1,1,1)\bigr)=\tfrac{1}{48}\Bigl(3\,I\otimes I+\sum_{i=1}^{5}\gamma_i\otimes\gamma_i\Bigr).
\]
By Lemma~\ref{lem:diag}\ref{d:even} the eigenvalues of $48\rho_0$ are $3+\ip{s}{(1,1,1,1,1)}$ over the even $s$, that is, $8$ once, $4$ ten times and $0$ five times. So $\rho_0$ is a state. Let $\Lambda_0\colon\M_4\to\M_4$ be the completely positive map with $C_{\Lambda_0}=4\rho_0$. Its values $\Lambda_0(E_{ij})$ are the outer blocks of $4\rho_0$, so $\Lambda_0(\M_4)\subseteq\cS_\C$.

Let $V=X\otimes Y$. Then $V$ is a Hermitian unitary with $V^{T}=-V$ and $V\gamma_\mu V=\gamma_\mu^{T}$ for all $\mu$. Let $\Delta(A)=\frac14\Tr(A)I$, let $\top$ be the transpose map, and let $\mathrm{Ad}_V(A)=VAV$. We claim that
\begin{equation}\label{eq:lambda0}
\Lambda_0=\tfrac23\Delta+\tfrac16\bigl(\top+\mathrm{Ad}_V\bigr).
\end{equation}
The Choi matrices of $\Delta$, $\top$ and $\mathrm{Ad}_V$ are $\frac14I\otimes I$, the swap operator and $(I\otimes V)\bigl(\sum_{i,j}E_{ij}\otimes E_{ij}\bigr)(I\otimes V)$. The matrices $I$, $\gamma_i$ and $i\gamma_i\gamma_j$ with $i<j$ form an orthogonal basis $\mathcal{B}$ of $\M_4$ consisting of Hermitian unitaries. In this basis the last two Choi matrices are $\frac14\sum_{B\in\mathcal{B}}B\otimes B$ and $\frac14\sum_{B\in\mathcal{B}}B\otimes VB^{T}V$. Here $VB^{T}V=B$ for $B\in\{I,\gamma_1,\dots,\gamma_5\}$ and $VB^{T}V=-B$ for the other elements of $\mathcal{B}$. So the Choi matrix of the right side of \eqref{eq:lambda0} is $\frac16I\otimes I+\frac1{12}\bigl(I\otimes I+\sum_i\gamma_i\otimes\gamma_i\bigr)=4\rho_0$. Since $\Delta$, $\top$ and $\mathrm{Ad}_V$ are self-adjoint, $\Lambda_0^{*}=\Lambda_0$. Thus $\Lambda_0$ is a spin-factor map in both senses of Definition~\ref{def:class}, and it is PPT by Theorem~\ref{thm:main}.

If $U$ is a unitary with $U^{T}VU=V$, then $\Lambda_0(UAU^{\dagger})=\overline{U}\Lambda_0(A)U^{T}$. So $\Lambda_0$ is conjugate symplectic covariant in the sense of \cite[Remark~2.11]{ParSp}. By \cite[Theorem~5.3]{ParSp}, $\Lambda_0\circ\Lambda_0$ is entanglement breaking (see also \cite{Pru25}). The state $\rho_0$ is the P\'al--V\'ertesi state for $d=4$ \cite{PV19}, in the form of \cite[Example~2.14]{ParSp} with $V$ in place of $\Omega_4$.

The state $\rho_0$ is entangled \cite{PV19}. We include the short proof in our notation. The projection $\Pi(A)=\frac14\sum_\mu\Tr(A\gamma_\mu)\gamma_\mu$ onto $\cS_\C$ is a positive map: if $A\succeq0$ and $e\in\R^5$ is a unit vector, then $\Tr(A\sum_ie_i\gamma_i)\le\Tr A$, since $\sum_ie_i\gamma_i$ has eigenvalues $\pm1$. Thus $(\Tr A\gamma_\mu)_\mu\in L$. If $\rho_0=\sum_tP_t\otimes Q_t$ with $P_t,Q_t\succeq0$, then applying $\Pi\otimes\Pi$, which fixes $\rho_0$, writes $\mathrm{diag}(3,1,1,1,1,1)$ as an element of $\Sep$. This contradicts \ref{H:diag}, since $3<5$. Hence $\Lambda_0$ is not entanglement breaking. By Theorem~\ref{thm:main}, $\Psi\circ\Lambda_0$ and $\Lambda_0\circ\Phi$ are entanglement breaking for all completely positive maps $\Psi,\Phi\colon\M_4\to\M_4$ with $\Psi(\M_4)\subseteq T_1\cS_\C T_1^{\dagger}$ and $\Phi^{*}(\M_4)\subseteq T_2\cS_\C T_2^{\dagger}$, where $T_1,T_2\in\GL$.
\end{example}

\begin{remark}
In the terminology of \cite{CMHW19}, Proposition~\ref{prop:qubit} says that each spin-factor map $\Psi\colon\M_k\to\M_4$ is $2$-entanglement breaking: $(\id_2\otimes\Psi)(Y)$ is positive semidefinite with outer blocks in $T\cS_\C T^{\dagger}$, hence separable, for all positive semidefinite $Y\in\M_2\otimes\M_k$. For maps on $\M_3$ the analogous property holds for all PPT maps, since PPT operators on $\C^2\otimes\C^3$ are separable; this is where the proof for $\M_3$ in \cite{CMHW19} starts. On $\M_4$, by contrast, it fails for general PPT maps, because PPT operators on $\C^2\otimes\C^4$ can be entangled.
\end{remark}

\end{document}